\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Return chords of a maximizing tree]{A return chord is necessary for a spatial volume maximizer with three leaves}
\begin{abstract}
Suppose a tree with three leaves maximizes the volume
of the convex hull among spatial continua of unit length.
Then some arm, after reaching the hull boundary, must
leave it through a straight chord with both endpoints
on the boundary. The proof approximates disjoint boundary
arcs on smooth strictly convex surfaces while controlling
lengths in three projections. Fine samples on these
surfaces admit a prescribed order of hull edges. This
allows the use of the junction pressure estimate even
when direct samples on the original boundary do not have
the required edges.
\end{abstract}
\maketitle

\section{The statement}
Let $E$ be an embedded tree of three rectifiable arcs
with one common endpoint $o$ and otherwise disjoint.
Suppose the arcs have outgoing unit tangent limits at
$o$. Set $K=\conv E$ and write $W=6\vol_3$. Consider
the maximum $M$ of $W(\conv C)$ over compact connected
$C\subset\R^3$ with $\mathcal H^1(C)\le1$, as in
\cite[II.4]{K}. We have $M\ge1/(3\sqrt3\pi)$ by
the helix. The tree reduction in \cite{Leaves} allows
a choice of optimizer with at most four leaves and
bounded variation tangents.

\begin{theorem}\label{main}
If $\mathcal H^1(E)=1$ and $W(K)=M$, then some arm
contains a nonconstant straight segment with endpoints
in $\partial K$ and relative interior in $\operatorname{int} K$.
The segment may start at $o$ if $o\in\partial K$.
\end{theorem}
This concerns the three-leaf case only. An initial
straight stem from an interior junction to the boundary
does not count as the required chord. In particular a
tree consisting of three such stems continued by
boundary arcs cannot maximize. The result is a necessary
condition.

The leaves are on $\partial K$, since trimming a short
terminal interval in the interior would preserve the
hull and allow scaling up. Similarly each open component
in the interior along an arm is straight by replacing
compact subintervals by chords. These replacements
preserve all extreme points and thus the hull. Hence
if the theorem fails, each arm consists of a possibly
empty initial straight stem followed by a boundary
arc, possibly a singleton. For a boundary junction all
three arms would lie entirely on the boundary.
The union of the boundary parts spans $K$, as every
extreme point of $K$ lies in $E$.

\section{Sampling boundary arcs}
For an oriented rectifiable arc $\gamma$ write
$P_z(\gamma)$ for its projected traversal length on
the plane perpendicular to a unit vector $z$. Thus it
is the integral of $|z\times\gamma'|$ in an absolutely
continuous parametrization.

\begin{lemma}\label{sample}
Given finitely many disjoint compact simple rectifiable
arcs or singletons on the boundary of a convex body in
$\R^3$, one can choose finite ordered lists, one for each
arc, with the following properties along a sequence.
\begin{enumerate}
\item Each list converges in Hausdorff distance to its arc
and the two end sites converge to the prescribed ends.
\item Every site is extreme in the hull of all sites.
Consecutive sites of a list are joined by exposed edges
of that hull.
\item For each of finitely many prescribed directions $z$,
the upper limit of the projected polygonal length of
each list is at most $P_z$ of the original arc.
\end{enumerate}
Sites may move off the original boundary.
\end{lemma}
\begin{proof}
We give the approximation details because perturbing
each site independently could change the lengths.

\smallskip
\noindent\emph{Smoothing the surface.}
Move the origin inside the body and let $p$ be its
gauge, so $p=1$ on the boundary. It is convex and
Lipschitz by subadditivity and the inscribed ball.
Convolve with a smooth nonnegative kernel of integral
one supported in the ball of radius $\epsilon$, then
add $\epsilon|x|^2$ to obtain $f_\epsilon$.
This is smooth with Hessian at least $2\epsilon I$,
converges locally uniformly to $p$, and has bounded
gradients on fixed compact sets uniformly for small
$\epsilon$. The level $f_\epsilon=1$ is a smooth closed
strictly convex surface with positive normal curvatures.
Indeed its gradient is nonzero there by the smaller
value at zero. Map each boundary point $x$ radially to
$\lambda_\epsilon(x)x$ on this level. This preserves
disjointness and injectivity and $\lambda_\epsilon\to1$
uniformly by comparison with $p$ on a fixed annulus.

For an arclength parametrization $x(s)$ let
$N_\epsilon=\nabla f_\epsilon(\lambda_\epsilon x)$.
By convexity
$\lambda_\epsilon N_\epsilon\cdot x\ge1-f_\epsilon(0)$.
The radial factors along the curve are absolutely
continuous by the implicit function theorem, with
\[
 \lambda_\epsilon'=-\lambda_\epsilon
               \frac{N_\epsilon\cdot x'}{N_\epsilon\cdot x}
                              \quad\text{almost everywhere}.
\]
At a differentiability point of $x$ every limit of
$N_\epsilon$ is a subgradient of $p$ at $x$, by passing
to the limit in the supporting inequalities. It annihilates
$x'$ by testing the two adjacent sides of the curve on
$p=1$. Thus $\lambda_\epsilon'\to0$ almost everywhere
with uniform bound. The moved velocities converge in
$L^1$ by dominated convergence, which gives all the
claimed projected length limits at this stage.

\smallskip
\noindent\emph{Smoothing the traces.}
On a fixed new surface approximate each nonsingleton
arc by short pieces obtained by radial projection of
chords of a fine partition back to this surface.
The radial map is smooth on an annulus containing all
short chords. Its derivative is Lipschitz there locally
with uniform bounds. A lifted chord of displacement $v$
has derivative $v+O(|v|^2)$ in unit interval time,
since its derivative varies by $O(|v|^2)$ and integrates
to $v$. The projected length increase over the original
subarc is therefore at most $O(|v|^2)$, summable to
$o(1)$ as the mesh decreases. The approximations converge
uniformly and stay disjoint between distinct arcs.

For each fixed partition one may first perturb the
finitely many nodes on the surface by arbitrarily small
amounts, with projected length change tending to zero,
so the corresponding arcs of great circles in radial
directions have only finitely many crossings and no
overlaps. This follows by avoiding finitely many planes
through the origin and pairs of directions when choosing
successive points. Erase loops between repeated points,
retaining a simple piecewise smooth path between the ends.
The projected lengths cannot increase. The erased parts
also have vanishing maximum diameter: two equal values
of uniformly converging approximations to a simple arc
must have parameter distance tending uniformly to zero
by uniform continuity of the inverse. This applies to
the full original parameter interval of each deletion,
even if some loops within it had already been erased.

One can round each remaining corner in a disjoint small
surface chart at arbitrarily small length cost. In detail,
in radial coordinates use central projection of the
sphere onto a tangent plane, making the two pieces
straight. If they do not already continue straight,
choose a coordinate increasing along both directed
pieces. The broken line is a graph with one change of
slope. Convolve this graph function locally with an
even smooth kernel of small support. It agrees with
the lines outside the rounding interval and has bounded
slope. Taking sufficiently small intervals at finitely
many corners preserves simplicity and disjointness.
This yields smooth regular arcs, with arbitrarily small
errors in Hausdorff distance and the upper bounds on
projected lengths.

\smallskip
\noindent\emph{Exposing the edges.}
Fix these smooth arcs on the smooth positively curved
surface. At a point $\gamma(s)$ of one such arc the
outward unit normal $N$ exposes it uniquely. For
arclength parameter, $N\cdot\gamma''(s)<0$ by the
positive second fundamental form. For two nearby
parameters $s<s'$ tilt $N$ by adding
\[
       -\gamma'(s)
       \frac{N\cdot(\gamma(s')-\gamma(s))}
            {\gamma'(s)\cdot(\gamma(s')-\gamma(s))}.
\]
This tends uniformly to zero and equalizes the support
values at the two points. The tilted functional is
strictly concave on a uniform small parameter interval
about $s$ by compactness. Hence it is strictly smaller
there outside $[s,s']$. On the rest of the arc and
the other arcs it stays strictly smaller for sufficiently
close parameters by compactness and unique exposure.
This also works at endpoints with one-sided intervals.
Thus taking sufficiently fine ordered samples gives
the asserted edges, as no sample is between consecutive
parameters. Strict convexity exposes all sites, including
singletons. Chords cannot increase projected traversal
length. Diagonal choice of the three approximation
stages proves the lemma.
\end{proof}

\section{Applying the junction pressure estimate}
Suppose no required chord exists. Let the outward
directions at $o$ be $u_a$ for $a=1,2,3$. They sum to
zero by the junction comparison of \cite{Leaves}.
Let $z_a$ be the cyclic differences of these three
vectors divided by $\sqrt3$. Use Lemma~\ref{sample}
on the three boundary parts for these directions.
If $o$ lies on the boundary, first trim an initial
interval of length tending to zero from each arm so
that the parts are disjoint, and take a diagonal sequence.
Connect $o$ to the first site in each list, giving a
formal three-arm tree. Use its step vectors $v_i$
directed outwards, including the three new connections,
but omit $o$ as a hull label. We do not require the
formal tree to be embedded. For each $a$,
\[
       \limsup\sum_i|z_a\times v_i|\le S_a,
        \qquad S_a=\int_E |z_a\times U|\,d\mathcal H^1 ,
\]
where $U$ is the unit tangent, because the initial
connections converge to the straight stems or to zero.

We recall why moving the samples off the tree and
omitting stems does not invalidate the pressure argument.
Write $g_a$ for the gradient of the oriented sum of
triangle determinants under translation of list $a$,
after triangulating the sampled hull boundary.
At zero these hulls converge to $K$ since the boundary
parts span it. At every fixed translation $w$ of list
$a$ their limit is contained in the hull obtained by
translating the entire original arm while keeping $o$
also on the stationary side. Denote six times the
volume of this latter hull by $G_a(w)$. The affine
tangent inequality of \cite[Section 2]{J} and boundedness
by testing both signs of coordinate translations imply
for each subsequential gradient limit $g$ that
\[
                 M+g\cdot w\le G_a(w).
\]
The proof needs only containment here. As in \cite{J},
$G_a(w)\le M(1+|w|)^3$, and
$G_a(-tu_a)\le M-3Mt+o(t)$ for $t\downarrow0$
by the balanced junction and shortening. Hence
$g_a\to3M u_a$.

For clarity the combinatorial part of \cite{J} uses
only the sampled sites, not the original positions.
Expanding the determinant gradients in the formal steps,
\[
                 g_a=\sum_{i<j} c_{aij}\,v_i\times v_j .
\]
For each pair the coefficients sum to zero and are
bounded in magnitude by one. Indeed cutting a formal
stem of the translated arm together with two steps
leaves three nonroot components that are intervals
of the ordered lists or have no sites. Their hull
vertices induce connected graphs when present by
Lemma~\ref{sample}. The four-colour lemma in \cite{J}
therefore applies.

The range of the numbers $u_a\cdot w$ equals
$\sqrt3\sum_a|z_a\cdot w|/2$. The zero-sum coefficient
bound and the planar pair estimate in \cite{Strain}
now give
\[
   \sum_a u_a\cdot g_a\le
   \frac{\sqrt3}{2}\sum_a\sum_{i<j}|\det(z_a,v_i,v_j)|
   \le\frac{\sqrt3}{2\pi}\sum_a
                       \left(\sum_i|z_a\times v_i|\right)^2 .
\]
By the three-projection variance lemma of \cite{J}
the \emph{original} maximizing tree satisfies
$\sum_a S_a^2\le47/24$. Taking limits yields
\[
           \sqrt3/\pi\le9M\le
                   \frac{\sqrt3}{2\pi}\frac{47}{24},
\]
a contradiction. This proves Theorem~\ref{main}.

\section{Scope}
An interior chord joining two boundary visits cannot
be replaced freely in this proof. Its endpoints need
not form a hull edge and a detour on the surface may
increase projected lengths. Neither the remaining
three-arm case nor the four-leaf case is excluded.

The file \texttt{Item20Trace.lean} checks supporting
scalar inequalities for radial perturbations, strict
support and the final gap. The surface approximation
and geometric pressure arguments are written proofs.

\end{document}